\pdftrailerid{}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=30mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,72,101}
\usepackage[colorlinks,allcolors=ink,pdfauthor={},pdftitle={Undecidable companion counts in one piecewise isomorphism class}]{hyperref}
\usepackage{enumitem}
\setlist{itemsep=2pt,topsep=4pt}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathbb L}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\fix}{\operatorname{Fix}}
\newcommand{\Red}{\mathcal R}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{remark}

\numberwithin{equation}{section}
\begin{document}
\begin{center}
{\LARGE\bfseries Undecidable companion counts in one\\[3pt] piecewise isomorphism class\par}
\end{center}
\begin{abstract}
A companion of a variety over the rationals is a variety isomorphic
to it over every completion. For each $h\ge2$ we construct a smooth
projective family over the projective line with either one or $h$
companion classes on rational fibres. The parameters yielding $h$
form a computably enumerable complete set. All input fibres are
piecewise isomorphic, yet the companions of each individual fibre
are distinguished in the reduced rational Grothendieck ring with
the affine line inverted. More generally we realize every finite
level of the Ershov hierarchy by a single inequality on the number
of companions. We determine the minimum number of distinct motivic
images for a given count in a class of products with $p$-group actions.

Independently of the family, we show that equality in this ring
implies isomorphism for finite \'etale schemes of degree at most $23$
over any field of characteristic zero. The bound is sharp for the
underlying group-theoretic test, whose first ambiguity we classify.
\end{abstract}

\section{The counting problem}

Write $c(Y)$ for the number of $\Q$-isomorphism classes of smooth
projective varieties $Y'$ satisfying
\[
                 Y'_{\Q_v}\simeq Y_{\Q_v}\qquad\text{for every place }v
                 \text{ of }\Q .
\]
We include $Y$ itself and the real place. Mazur asked whether this number
is always finite \cite[\S5, Conjecture 1]{Mazur}. An earlier preprint
\cite{six} constructs a sixfold with infinitely many companions.
Here we ask a different question. If we know in advance that there are at
most two classes, can we tell whether the second exists?

Even with an explicit family and a rational parameter as input, the answer
is negative. The obstruction occurs when two varieties become isomorphic
and one may permute their copies. At that point two locally indistinguishable
actions on six letters become available. To get an \emph{exact} count, we
must exclude all other forms, including those whose fields of definition
are much larger than the field used to construct the two actions.

In the Grothendieck ring $K_0(\Var_{\Q})$ of varieties, the scissor relation is
$[V]=[Z]+[V\setminus Z]$ for a closed subvariety $Z\subset V$, and
multiplication is induced by products. Set
\[
 \LL=[\mathbb A^1_{\Q}],\qquad
 \Red=\bigl(K_0(\Var_{\Q})[\LL^{-1}]\otimes_{\mathbb Z}\Q\bigr)_{\rm red},
\]
where reduction means quotient by the nilradical. Varieties are
\emph{piecewise isomorphic} if they have finite partitions into matching
isomorphic locally closed subvarieties over the ground field. They
then have equal classes before any of the indicated operations.

\begin{mainthm}\label{A}
For every integer $h\ge2$ there exists a smooth projective morphism
$Y\to\PP^1_{\Q}$ with geometrically integral fibres such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c(Y_t)\in\{1,h\}$ for every $t\in\PP^1(\Q)$, and
$\{t:c(Y_t)=h\}$ is computably enumerable complete under many-one reductions.
\item All rational fibres are piecewise isomorphic over $\Q$ and contain
a common dense open up to $\Q$-isomorphism. The complex fibres are simply
connected, mutually diffeomorphic and of Kodaira dimension zero.
\item For each rational $t$, distinct companion classes of $Y_t$ have
distinct images in $\Red$.
\end{enumerate}
\end{mainthm}

Consequently even the number of distinct classes in $\Red$ occurring among
the companions cannot be computed on this family. The input class
$[Y_t]$ is constant. In particular the count does not descend to that class.

We use the usual effective coding of $\PP^1(\Q)$ by reduced fractions and
a symbol for infinity. A set is computably enumerable (c.e.) if its
elements can be listed by an algorithm. Completeness means that every
c.e. set is its inverse image under a total computable map. A c.e.
equivalence relation is universal if every c.e. equivalence relation on
$\N$ reduces to it by a computable map preserving and reflecting equivalence.
See Andrews et al.\ \cite{ceers} for this terminology.

\begin{mainthm}\label{B}
For each $m\ge1$ there is one smooth projective family over
$(\PP^1_{\Q})^{m+1}$ with companion counts between $1$ and $m+1$ on
rational parameters. The functions obtained by evaluating these counts
along computable sequences of rational parameters are exactly the
functions $f:\N\to\{1,\ldots,m+1\}$ for which each
$\{n:f(n)\ge j\}$ is c.e. The geometric conclusions and the separation
in Theorem~\ref{A}\textup{(ii)--(iii)} hold as well.
\end{mainthm}

\begin{mainthm}\label{C}
There is a smooth projective family $P$ over $(\PP^1_{\Q})^2$ such that
$P(s,t)$ and $P(t,s)$ are companions and piecewise isomorphic for all
rational $s,t$. The relation
\[
                 s\equiv t\quad\Longleftrightarrow\quad
                 P(s,t)\simeq_{\Q}P(t,s)
\]
is a universal c.e. equivalence relation. The number of companion
classes of $P(s,t)$ is three if $s\equiv t$ and four otherwise.
In either case they represent exactly three classes in $\Red$.
\end{mainthm}

Theorem~\ref{C} shows why the specification of the family in
Theorem~\ref{B} matters. On the family $P$ the condition $c\ge4$ is the
complement of a universal c.e. equivalence relation and is not c.e.

\paragraph{A degree bound independent of the geometric construction.}
Lin, Shinder and Zimmermann \cite[Question 1.2(b)]{LSZ} ask about
$\LL$-equivalence of zero-dimensional varieties. Our argument
applies even after rationalization and removal of nilpotents.

\begin{mainthm}\label{D}
Over any characteristic-zero field, finite \'etale schemes of degree
at most $23$ with equal classes in the reduced rational Grothendieck
ring localized at $\LL$ are isomorphic.
\end{mainthm}

The proof in Sections 6 and 7 is independent of the K3 input.
It uses the realization in Section~\ref{sec:marks} to pass from the
ring to fixed-point counts at subgroups. At degree $24$ the first
ambiguity for this test is forced by a specific dihedral action.
We do not deduce $\LL$-equivalence of that pair.

\paragraph{Beyond semicomputable counts.}
Section~\ref{sec:changes} gives a sharp lower bound for the number
of images of companions and a classification of the decision problems
obtained by testing counts in fixed products. For example, one can
recover a complete finite table of geometric isomorphisms from a
single integer even when the set of companion images in $\Red$ is
constant. If one keeps only a threshold test on that integer, one
still obtains complete sets at every finite level of the Ershov
hierarchy. The proofs use the finite partition of the parameters into
isomorphism types. The partition can be approximated by successive
mergers even though it cannot in general be computed.

\paragraph{Inputs and division of the proof.}
We use the universal isomorphism family of \cite{iso}, specifically
its Theorems A and B and the construction in Sections 6, 7 and 10.
We explain which features of the construction are essential.
Universality of a two-input isomorphism problem alone gives no count.
Section~\ref{sec:geometry} establishes the additional rigidity under
products. Section~\ref{sec:descent} classifies the forms and computes a
complete local equivalence class of finite sets using the classical
Klein four relation \cite[Example 2.7]{LSZ}. Section~\ref{sec:counts}
builds the families. Section~\ref{sec:marks} proves the stronger
separation assertion for arbitrary finite $p$-group actions. The argument
there uses Bittner's presentation \cite{Bittner} and the Brauer quotient
from modular representation theory \cite{BT}. In particular the
permutation character, which is the same on the two sides of the
Klein four relation, is insufficient for the last step.

\section{Product rigidity for the input family}\label{sec:geometry}

\subsection{The cited construction}
Write $X_t$ for the fibre at $t$ in the family of
\cite[\S\S10.1--10.2]{iso}. We take the original family with a K3
surface for the auxiliary factor. In particular we do not need a
Hilbert property or a density hypothesis on the other factors.
The following are the inputs from that preprint.
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item The family is smooth projective over $\PP^1_{\Q}$ with geometrically
integral fibres. On rational parameters $s\sim t$, meaning
$X_s\simeq_{\overline{\Q}} X_t$, is a universal c.e. equivalence relation.
The class of $1$ is c.e. complete. The complex fibres are simply connected
and mutually diffeomorphic, with Kodaira dimension zero
\cite[Theorem A]{iso}.
\item Each $X_t$ has a birational morphism to the same product
\[
               Z=T\times \prod_{i=1}^{r} S_i^3
\]
of K3 surfaces over $\Q$. The auxiliary surface $T$ of van Luijk
\cite[Theorem 1.6]{vL} has trivial geometric automorphism group.
Each $S_i$ carries disjoint parametrized rational curves $C_i,D_i$.
Their ordered geometric stabilizer is generated by three rational
involutions, and its subgroup preserving a nonzero regular two-form
is free of rank two \cite[Theorem B]{iso}. In particular $S_i$ is never
geometrically isomorphic to $T$.
\item In the first blowup the centers are disjoint smooth irreducible
subvarieties of codimension at least two, each at a different rational
point of $T$. They include a separate mark for each curve $C_i,D_i$
on \emph{each} copy of $S_i$, with all other $S$-coordinates free.
Each triple has a small diagonal center. Other centers impose graph and
point conditions. A second blowup uses a smooth quadric in the
exceptional divisor over each small diagonal. Only one first center moves,
at its own fixed level, with one $S$-coordinate fixed at the point
parametrized by $t$ on a marked curve
\cite[Proposition 6.7, Theorem 6.8 and Proposition 7.12]{iso}.
\end{enumerate}
These are preprint inputs. All further properties used for counting are
proved below from this description, including the assertion about
\emph{every} geometric isomorphism. In particular one cannot infer
rationality of each isomorphism merely from the existence of a rational one.

The automorphisms of the K3 surfaces over an algebraic closure of $\Q$
remain the full automorphism groups over larger algebraically closed
fields of characteristic zero. Indeed the automorphism scheme is locally
of finite type, by the graph description inside Hilbert schemes. Its
tangent space at each geometric point is zero since contraction with
the volume form identifies vector fields with one-forms. Over
$\overline{\Q}$ each point therefore lies on a zero-dimensional component,
and extension of algebraically closed fields adds no points.
The same argument applies to isomorphisms between two such surfaces.

\subsection{Remembering whole factors}

\begin{lem}\label{lem:split}
A birational map between products of K3 surfaces over an algebraically
closed field of characteristic zero permutes the individual surfaces up
to isomorphism and is regular.
\end{lem}
\begin{proof}
A birational map pulls back global regular differential forms
isomorphically. Indeed properness gives a domain of definition containing
the codimension-one points on the smooth source, and forms extend across
the complement by local freeness and normality. In degree two a basis
consists of the volume forms pulled back from the individual factors.
The lines they span are exactly the lines of forms with square zero,
since the products of distinct basis elements are independent by
the product formula for differential forms. Pullback thus permutes these
lines. On the isomorphism open the kernel of each form recovers the
tangent directions in all the other factors. Hence the corresponding
component map has differential zero on the geometric generic fibre of
one projection. It is constant there by characteristic zero, and the
constant descends to the function field of the base since that fibre
is geometrically integral. This gives a rational factorization through
the projection. Applying the same argument to the inverse gives
birational maps of individual K3 surfaces. These are isomorphisms by
uniqueness of the smooth minimal model for surfaces of nonnegative
Kodaira dimension \cite{BHPV}. To use the complex statement over any
algebraically closed field of characteristic zero, descend the surfaces
and the birational maps to a finitely generated field and embed it in
$\C$. The two projections from the closure of the graph are isomorphisms
after this base change, hence already over the field of definition.
\end{proof}

\begin{prop}\label{rigidity}
For rational $t$, the geometric automorphism group of $X_t$ is
torsion-free. Every geometric isomorphism between finite products of
rational fibres permutes whole fibres and is a product of isomorphisms
between the matched fibres. Every such isomorphism is defined over $\Q$.
\end{prop}
\begin{proof}
First take one fibre on each side. Conjugating an isomorphism by the
two blowdowns gives an automorphism of $Z$ by Lemma~\ref{lem:split}.
The two resulting morphisms to $Z$ agree on a dense open, hence
everywhere. Their loci of positive-dimensional fibres in $Z$ are
exactly the unions of first centers. Indeed the first blowup has a
positive-dimensional projective space over each point of a center,
and the second is surjective and an isomorphism away from the inverse
image of those centers.

The surface $T$ is fixed pointwise, so centers match separately at each
level. Each curve mark singles out its surface coordinate, excluding
permutations even among isomorphic copies. Both curves are preserved.
The diagonal center forces the three actions on $S_i$ to agree.
The induced map lifts to the first blowup. Applying the same
positive-fibre test there recovers the second centers. To see what
they impose, write the normal directions at a small diagonal as
$[v:w:a:b]$, with $v,w$ the differences of two surface tangent vectors
from the first one and $(a,b)$ the two directions on $T$.
The center has equation
\[
                        \omega_i(v,w)=a^2+b^2
\]
for a volume form $\omega_i$ on $S_i$. The action fixes $(a,b)$
and scales the left side by its scalar on $\omega_i$. Taking $a=1,b=0$
shows that this scalar is one. Thus every automorphism injects, by its
action downstairs, into the product of the free groups in (G2).
All surface maps are rational over $\Q$ by (G2). The original
isomorphism is determined by these maps on a dense open, hence is
Galois invariant and descends to $\Q$.

For products of $a$ and $b$ fibres, dimension gives $a=b$. The case of
empty products is immediate. We obtain an automorphism of $Z^a$ as
before. The irreducible components of the positive-dimensional fibre
locus are the individual first centers in one block times the full
remaining blocks. These components are distinct and none contains
another. For each component record the set of K3 coordinates to which
its projection is not surjective. Join two coordinates when they occur
together in such a set. This graph is preserved by the recovered
permutation. No edge crosses between blocks. The curve marks connect
each nonauxiliary coordinate to its own $T$-coordinate. Hence its
connected components are precisely the blocks. This argument does not
require that projections of a diagonal detect its support.

After permuting blocks the original map splits into rational maps on
a dense product open. Fix geometric points in the other factors of this
open, include the chosen factor in the full product and project the
given isomorphism onto its matched factor. This extends the corresponding
rational map to a morphism. The inverse gives inverse morphisms by
density. The one-fibre argument now proves the rationality assertion.
\end{proof}

\subsection{Varying the center}

The second centers and all fixed first centers are disjoint from the
moving level. We can thus perform the moving blowup last, writing
$X_t=\operatorname{Bl}_{C_t}W$ with $W$ fixed. Here $C_t$ denotes the
moving center, independently of the earlier curve labels. For different
parameters these centers are disjoint copies of a fixed product of
K3 surfaces. Their normal bundles are trivial of the same rank, since
only a point on one surface and a point on $T$ have been fixed.

For $s\ne t$ partition $X_s$ into the preimage of
$W\setminus(C_s\cup C_t)$, its exceptional divisor and the unchanged
copy of $C_t$. Match with the corresponding three pieces of $X_t$.
The exceptional divisors are projective bundles of the same trivial
bundle rank over isomorphic bases. This gives piecewise isomorphism
over $\Q$ with one open piece and two disjoint closed pieces.
Removing the entire moving level gives a common dense open for all
parameters.

\section{Descent and a six-letter calculation}\label{sec:descent}

Let $k$ have characteristic zero and write $\Gamma_k=\Gal(\bar k/k)$.
All Galois sets are finite and continuous. For such a set $A$ and a
projective $k$-variety $X$, write $X^A$ for the product indexed by $A$
with the factors permuted by descent. Equivalently, for the finite
\'etale scheme corresponding to $A$, base change $X$ to that scheme and
take restriction of scalars back to $k$. This operation commutes with
extension of the base field and takes disjoint unions to products.
It also works relatively for a projective family. Over a finite Galois
splitting field, the external tensor product of the same relatively
ample bundle on each copy has a permutation linearization, giving
effective projective descent. Smoothness and geometric integrality
of the fibres can be checked after splitting. For general descent and
forms see \cite[Chapter III, \S1]{Serre}.

\begin{prop}\label{forms}
Take a finite list of rational parameters and group them according to
$\sim$, with representatives $u_i$ and multiplicities $d_i$. The
$k$-forms of the geometric product are in bijection with tuples of
isomorphism classes of $\Gamma_k$-sets $A_i$ of sizes $d_i$.
The corresponding variety is $\prod_i X_{u_i}^{A_i}$ over $k$.
\end{prop}
\begin{proof}
Proposition~\ref{rigidity} permits the choice of a split model
$\prod_i X_{u_i}^{d_i}$ over $\Q$. For
$G_i=\Aut(X_{u_i,\bar k})$ its geometric automorphism group is
\[
                  \prod_i\bigl(G_i^{d_i}\rtimes\mathfrak S_{d_i}\bigr),
\]
with trivial Galois action. An isomorphism to the split model is defined
over a finite Galois extension. The descent cocycle is therefore a
finite-image homomorphism to this group, up to conjugacy.

In one block let $H$ be the finite image. In each orbit of positions
choose a base position. Its stabilizer acts on the corresponding copy
through a finite subgroup of $G_i$, necessarily trivial. Transport the
identification of the base copy to each position in the orbit using $H$.
It is independent of the transporter precisely because the stabilizer
acts trivially. These identifications conjugate the action to a pure
permutation action. Projection to the symmetric group shows that
different isomorphism classes of sets cannot become conjugate. The
construction of $X^A$ realizes every permutation action.
\end{proof}

An isomorphism over even one completion implies geometric isomorphism
over $\overline{\Q}$. Indeed the isomorphism, inverse and both identities
spread out over a nonzero finitely generated $\Q$-subalgebra of the
completion. Specialize at a closed point. Hence Proposition~\ref{forms}
accounts for \emph{all} companions. After choosing embeddings at the
places, comparison over $\Q_v$ is exactly comparison of the restrictions
of the sets to $\Gamma_{\Q_v}$ separately in each block. The criterion
is independent of the choices because they differ by conjugation.

\begin{lem}\label{Cheb}
If two $\Gamma_{\Q}$-sets are isomorphic over every completion, their
permutation characters agree. If the first action factors through a
given finite Galois quotient, so does the second. When all decomposition
groups of this quotient are cyclic, equality of characters on the
quotient suffices for local isomorphism.
\end{lem}
\begin{proof}
Use a common finite Galois quotient. By the Chebotarev density theorem
\cite[Chapter VII, \S13]{Neukirch} each conjugacy class is represented
by an unramified Frobenius. Its numbers of fixed points agree.
An element in the kernel of the first action therefore fixes every
point in the second. Finally, on a cyclic group with generator $g$ the
numbers of fixed points of $g^j$ determine the cycle counts, by inversion
of $\#\fix(g^j)=\sum_{d\mid j}d\,n_d$ where $n_d$ counts cycles of length
$d$. Apply this at every place, including the ramified ones.
\end{proof}

Let $L=\Q(\sqrt{13},\sqrt{17})$ and $V=\Gal(L/\Q)\simeq C_2^2$.
Every decomposition group is cyclic. Away from $2,13,17$ finite
places are unramified. At $13$ and $17$ respectively use
$17\equiv4\bmod 13$ and $13\equiv8^2\bmod 17$ and Hensel's lemma.
At two, $17\equiv1\bmod 8$ is a square in $\Q_2$, and at infinity
the extension is totally real.

Denote by $\one$ a fixed point, by $B$ the regular $V$-set and by $D$
the disjoint union of the three $V/H$ for subgroups $H$ of order two.
We use addition for disjoint union. The classical Gassmann pair
\cite[Example 2.7(1)]{LSZ} is
\[
                        S=B+2\one,\qquad D.
\]
They have six elements and each nonidentity element fixes two on
either side. In particular they are locally isomorphic. Their numbers
of points fixed by the \emph{whole} group $V$ are two and zero.

\begin{lem}\label{list}
The complete list up to isomorphism of $\Gamma_{\Q}$-sets everywhere
locally isomorphic to $a\one+bB$, for $a,b\ge0$, is
\begin{equation}\label{eq:list}
 (a-2j)\one+(b-j)B+jD,\qquad
        0\le j\le\min\{b,\lfloor a/2\rfloor\}.
\end{equation}
\end{lem}
\begin{proof}
Lemma~\ref{Cheb} shows that every candidate is a $V$-set. Write $a',b'$
for its numbers of singleton and regular orbits, and $j_H$ for the
number of orbits of type $V/H$. A generator of $H$ fixes $a'+2j_H$
points. This must equal $a$ for every $H$. Hence all $j_H$ coincide,
say with $j$, and $a'=a-2j$. Equality of cardinalities now gives
$b'=b-j$. Conversely these data give the required character and hence
all the local isomorphisms. Distinct $j$ give distinct numbers of
singleton orbits.
\end{proof}

The multiplicity six is sharp for a failure of uniqueness in a block.
Indeed Gassmann equivalent finite sets of cardinality at most five are
isomorphic by \cite[Proposition 2.5]{LSZ}. Thus every form with each
$d_i\le5$ in Proposition~\ref{forms} has one companion class, regardless
of the overall number of factors. For six isomorphic factors the two
forms $X^S$ and $X^D$ exhibit a failure.

\section{Putting the local choices into a family}\label{sec:counts}

All indexing sets in this section carry the action obtained from $V$.
We abbreviate a repeated product by writing a formal sum in the exponent,
so that $X^{a\one+bB}$ has $a+4b$ geometric factors. A subscript $1$
on $X$ denotes the rational parameter $1$.

\subsection{The one-parameter jump}

Fix $m=h-1$ and take
\begin{equation}\label{eq:Y}
                 Y_t=X_1^{mB+\one}\times X_t^{(2m-1)\one}.
\end{equation}
This is a family over $\PP^1_{\Q}$ because only the second term varies.
If $t\not\sim1$, Proposition~\ref{forms} keeps the two types separate.
For the first type $a=1$ and for the second $b=0$. Both give a unique
choice in \eqref{eq:list}. If $t\sim1$ we can combine the blocks to get
$2m\one+mB$. Now $j$ ranges from zero to $m$ inclusive. This proves
Theorem~\ref{A}(i) by (G1). For $h=2$, for instance, one has a fixed
five-factor form and one moving copy. There is room to use the
six-letter relation exactly when that last copy can join the others.

The first factor of \eqref{eq:Y} is constant over $\Q$. Products of
the stratifications from Section~\ref{sec:geometry} give the required
piecewise isomorphisms, and likewise for the common open. After base
change to $\C$ all these products split. Simple connectivity and
diffeomorphism type follow immediately. Each product is birational to
a product of K3 surfaces, so has Kodaira dimension zero by birational
invariance of the plurigenera. This proves (ii).

\subsection{Realizing a bounded function}

Over the product of $m+1$ parameter lines use the family
\[
         Y(u_0,\ldots,u_m)=X_{u_0}^{mB}\times
                          \prod_{i=1}^m X_{u_i}^{2\one}.
\]
Write $r_0=\#\{i:1\le i\le m,\ u_i\sim u_0\}$. The block of $u_0$
has indexing set $2r_0\one+mB$ and all other blocks have trivial
actions. It follows that
\begin{equation}\label{eq:f}
                       c(Y(u_0,\ldots,u_m))=1+r_0 .
\end{equation}
For each computable parameter sequence, the upper level sets of this
count are c.e. by simultaneous enumeration of the finitely many tests
$u_i\sim u_0$.

Conversely, given $f$ as in Theorem~\ref{B}, use symbols $(n,i)$ for
$n\in\N$ and $0\le i\le m$. Put an edge between $(n,i)$ and $(n,0)$
for $1\le i\le m$ whenever $f(n)\ge i+1$. Connectivity is a c.e.
equivalence relation, by enumerating finite paths and the diagonal.
The symbols have a computable coding by $\N$. Universality in (G1)
therefore gives a computable assignment $(n,i)\mapsto u_i(n)$
preserving and reflecting connectivity. Equation~\eqref{eq:f} has
value $f(n)$ on this sequence. No decision of a negative instance is
used. The choice of the family depends only on $m$.

\begin{lem}\label{pieces}
For any fixed Galois set $A$, the varieties $X_s^A$ and $X_t^A$ for
rational parameters are piecewise isomorphic over $\Q$. They also
contain isomorphic copies of a fixed dense open independent of the
parameter.
\end{lem}
\begin{proof}
The assertion is clear for $s=t$. Otherwise use the common open and
two disjoint closed pieces of Section~\ref{sec:geometry}. In the split
product, stratify by the number of coordinates in the union of the
closed pieces. Having at least a given number is a closed condition.
Within an exact-number stratum, each assignment of the three pieces to
the coordinates cuts out an open and closed subset. Indeed the closed
coordinates are specified by closed conditions, and each of the two
possible closed pieces is clopen in their union. The assignments give
a finite disjoint closed cover. Product isomorphisms thus glue on the
stratum and commute with the descent permutations. Descend the strata
and their isomorphisms. For the final assertion use the product indexed
by $A$ of the open obtained by removing the entire moving level.
\end{proof}

This lemma deals in particular with the varying nonsplit first factor
in Theorem~\ref{B}. The other geometric properties follow as for
\eqref{eq:Y}.

\subsection{Interchanging two parameters}

Take
\[
                       P(s,t)=X_s^S\times X_t^D .
\]
The equality of the local restrictions of $S$ and $D$ gives a local
isomorphism with $P(t,s)$ everywhere. Lemma~\ref{pieces} gives a
piecewise isomorphism. When $s\not\sim t$, the labels must be kept
separate. Each of the two blocks admits exactly the choices $S,D$.
There are four classes and swapping the sets changes the class. When
$s\sim t$ there is one block and $S+D$ is locally equivalent to $2S$.
There are then three classes by Lemma~\ref{list}, and interchanging
parameters gives an isomorphism. Thus the relation in Theorem~\ref{C}
is precisely $\sim$. In all three constructions, specifying the
rational parameters gives the inputs in fixed projective families.
One may fix relative projective embeddings and equations once and for
all. None of the reductions requires locating these equations as a
function of a machine index.

\section{Recovering the total Galois set}\label{sec:marks}

The disjoint union of the indexing sets forgets their assignment to
geometric types. We now determine exactly what survives this loss of
information in the Grothendieck ring for $p$-group actions. For context
on inverting $\LL$ see \cite{KS,Ekedahl}. The calculation uses split
cohomology classes, without imposing relations for nonsplit short
exact sequences.

\begin{thm}\label{thm:total}
Let $Z_1,Z_2$ be products of the form $\prod_i X_{u_i}^{A_i}$ over
$\Q$, with the lists and rational parameters allowed to differ.
Assume that all indexing actions factor through one finite $p$-group
$G$ for a prime $p$, a quotient of $\Gamma_{\Q}$. Write $A^{(j)}$
for the disjoint union of the indexing sets of $Z_j$. Then the
following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A^{(1)}\simeq A^{(2)}$ as $G$-sets.
\item $Z_1$ and $Z_2$ are piecewise isomorphic over $\Q$.
\item $[Z_1]=[Z_2]$ in $\Red$.
\end{enumerate}
\end{thm}

By Lemma~\ref{pieces}, each product is piecewise isomorphic to
$X_1^{A^{(j)}}$. Hence (a) implies (b), and (b) implies (c) by scissors.
The following two steps prove the converse.

\subsection{A split realization in finite coefficients}

Let $K^\oplus_p$ be the abelian group on isomorphism classes of finite
dimensional continuous $\F_p$-representations of $\Gamma_{\Q}$ modulo
$[M\oplus N]=[M]+[N]$. Tensor product over $\F_p$ defines multiplication.
For $X$ smooth projective write $H^i(X)$ for
$H^i_{\et}(X_{\overline{\Q}},\F_p)$ and set
\[
                 \Phi_p(X)=\sum_{i\ge0}[H^i(X)]z^i.
\]

\begin{lem}\label{realization}
This prescription induces a ring homomorphism
$K_0(\Var_{\Q})\to K^\oplus_p[z]$ with
$\Phi_p(\LL)=[\F_p(-1)]z^2$.
\end{lem}
\begin{proof}
By Bittner's presentation \cite[Theorem 3.1]{Bittner} it suffices for
additivity to check the empty scheme and smooth blowup relations.
Let $\pi:\widetilde X\to X$ blow up a smooth center $C$ of codimension $d$
with exceptional divisor $j:E\hookrightarrow\widetilde X$ and projection
$q:E\to C$. The standard decompositions are
\begin{align*}
 H^i(E)&\simeq\bigoplus_{a=0}^{d-1}H^{i-2a}(C)(-a),\\
 H^i(\widetilde X)&\simeq H^i(X)\oplus
                  \bigoplus_{a=1}^{d-1}H^{i-2a}(C)(-a).
\end{align*}
For clarity, these are equivariant \emph{direct sums}. In the first
map use $q^*$ and powers of $\xi=c_1(\mathcal O_E(1))$. In the second
use $\pi^*$ and $j_*(\xi^{a-1}q^*(-))$. The first formula is the
projective bundle formula. For the second, the exact sequence of the
blowup square has consecutive terms
\[
 H^i(X)\longrightarrow H^i(\widetilde X)\oplus H^i(C)
               \xrightarrow{\,j^*-q^*\,} H^i(E).
\]
It follows by comparing the two localization sequences with compact
supports for the identical complements. The right arrow is surjective
in every degree since $j^*j_*$ multiplies by $-\xi$. Thus the left
arrow is injective and the indicated lifts of the positive powers of
$\xi$ give the asserted splitting. These maps are defined over $\Q$.
Equivalently their identities can be checked after comparison with
singular cohomology \cite{Milne}. The extra terms are precisely those
of $E$ minus $C$. Disjoint centers of different codimensions can be
treated separately. K\"unneth over a field gives multiplicativity on
the smooth projective generators, and $\PP^1$ gives the value on $\LL$.
\end{proof}

The Tate factor is a unit, so we may invert $\LL$ after passing to
Laurent polynomials. We also tensor this target with $\Q$. We do
\emph{not} assume that the target is reduced.

By simple connectivity and comparison, $H^1(X_t)=0$. By the last
blowup description, $M=H^2(X_t)$ is the same Galois module up to
isomorphism for every rational parameter, and it contains
$\F_p(-1)$ as a direct summand. Indeed the moving center is geometrically
connected of codimension four. K\"unneth and the permutation descent
give
\begin{equation}\label{eq:M}
 H^2(Z_j)\simeq M\otimes_{\F_p}\F_p[A^{(j)}].
\end{equation}
Here one chooses a single identification with $M$ on each block.
The permutation merely exchanges the degree-two summands, and there
are no cross terms from degree one.

\subsection{Marks and the nilradical}

Suppose the two $G$-sets are nonisomorphic. Some subgroup $H\le G$
has distinct numbers of fixed points on them. Indeed, in the difference
of their orbit decompositions choose a stabilizer of maximal order with
nonzero coefficient, up to conjugacy. The mark at this stabilizer sees
no larger term and sees its own orbit with multiplicity
$|N_G(H)/H|>0$. Write
\[
                e=|(A^{(1)})^H|-|(A^{(2)})^H|\ne0 .
\]
In particular one must allow proper $H$, even the identity.

Let $u$ be the difference of the two classes in \eqref{eq:M} in
$K^\oplus_p$. We show that $u^n$ is nontorsion for every $n\ge1$.
Choose a finite quotient $F$ of $\Gamma_{\Q}$ through which both $M$
and the map to $G$ factor. Inflation from the split representation
group of $F$ is injective. Indeed taking invariants under the kernel
of $\Gamma_{\Q}\to F$ is additive for direct sums and is a left inverse.
We can therefore test each power inside the finite group.
In the inverse image of $H$ in $F$ take a Sylow $p$-subgroup $U$.
It maps onto $H$, since the
index of its image is both prime to $p$ and a power of $p$.

Restrict to $U$. On a module $E$ take the dimension of its Brauer
quotient
\[
        b_U(E)=\dim_{\F_p}\left(
        E^U\Big/\sum_{J<U}\operatorname{Tr}_J^U(E^J)\right),
       \qquad
       \operatorname{Tr}_J^U(v)=\sum_{g\in U/J}gv .
\]
This is additive for direct sums. It is one on the trivial module
since every proper index is divisible by $p$. It vanishes on every
module induced from a proper subgroup $J$ of $U$. Indeed an invariant
in such a module is the transfer of its component at the identity
coset, which is $J$-fixed. Tensoring any such induced module with an
arbitrary module still gives an induced module from $J$, by the tensor
identity. These elementary facts suffice here. We do not use
multiplicativity of the Brauer construction on arbitrary modules.

The nonfixed orbits on restriction to $U$ are induced from proper
subgroups, and the difference of the fixed-point counts is $e$.
Expand the tensor power of the virtual difference. All terms involving
a nonfixed orbit disappear under $b_U$, giving
\[
                 b_U(u^n)=e^n\, b_U(M^{\otimes n})\ne0 .
\]
The last factor is positive because the Tate summand becomes trivial
on the $p$-group $U$ and its tensor power is a direct summand.
This contradicts the proposed relation, also for any positive integer
multiple. In particular the argument remains valid if $p$ divides $e$,
as the dimensions are integers.

The polynomial $\Phi_p(Z_1)-\Phi_p(Z_2)$ has vanishing constant and
linear coefficients. The coefficient in degree $2n$ of its $n$th
power is $u^n$. It survives rationalization and passage to Laurent
polynomials. No power of the original difference vanishes in
$K_0(\Var_{\Q})[\LL^{-1}]\otimes\Q$. This rules out (c) and proves
Theorem~\ref{thm:total}.

\subsection{Completion of the counts}

In \eqref{eq:Y} and \eqref{eq:f} at most one geometric type gives
a choice. As $j$ varies in \eqref{eq:list}, the total number of
$V$-fixed points changes by two per step. Thus Theorem~\ref{thm:total}
distinguishes every companion class in $\Red$, finishing
Theorems~\ref{A} and~\ref{B}. For Theorem~\ref{C}, the possible totals
are $2S$, $S+D$ and $2D$, with respectively four, two and zero
$V$-fixed points. If there are four classes, precisely the two
assignments with total $S+D$ coincide piecewise. This proves the
remaining assertion.

The distinction can be phrased as follows. Descent remembers how the
finite set is divided among the different isomorphism types.
The reduced localized class in this construction remembers the finite
set and forgets that division. The two counts agree exactly when this
forgetful operation is injective on the available companion classes.

\subsection{A general counting formula}

The same proof gives a finite description of both counts for a
specified indexing action. Let $G$ be any finite Galois quotient of
$\Gamma_{\Q}$, and let $\mathcal D$ contain one representative of
each conjugacy class of decomposition groups occurring in $G$.
This finite list consists of the cyclic subgroups up to conjugacy,
by Chebotarev, together with any additional groups at ramified places.
Write $B^+(G)$ for the monoid of finite $G$-sets up to isomorphism,
with addition given by disjoint union. For $A\in B^+(G)$ put
\[
 \mathcal L(A)=\{A'\in B^+(G):
              A'|_D\simeq A|_D\text{ for all }D\in\mathcal D\}.
\]
In orbit multiplicities this is the set of nonnegative integral solutions
of a finite linear system, with a bound on every coordinate since
the total cardinality is prescribed.

\begin{cor}
Let $Z=\prod_{i=1}^a X_{u_i}^{A_i}$ with pairwise inequivalent $u_i$
and $A_i\in B^+(G)$. Then
\[
 c(Z)=\prod_{i=1}^a|\mathcal L(A_i)|.
\]
If $G$ is a $p$-group, the number of distinct images of companions in
$\Red$ equals the cardinality of the sumset
\[
                   \mathcal L(A_1)+\cdots+\mathcal L(A_a)
                   \quad\text{in } B^+(G).
\]
\end{cor}
\begin{proof}
Proposition~\ref{forms} gives independent choices by type, and
Lemma~\ref{Cheb} forces each action to factor through $G$. For that quotient
the local restrictions are exactly the tests defining $\mathcal L$.
Theorem~\ref{thm:total} identifies equality of classes with equality
of the sums. This proves both formulas.
\end{proof}

For example, with $a$ distinct types and one copy of $S$ per type
the formulas give $2^a$ companion classes but only $a+1$ images in
$\Red$, indexed by the number of summands replaced by $D$.
Arbitrarily many distinct types exist by universality applied to
equality on $\N$. The hypothesis that the types have been separated
is essential for using the formulas algorithmically. Determining that
partition from rational parameters is precisely the undecidable step.

\section{Finite \'etale schemes and the six-point example}

For finite \'etale schemes the degree-zero coefficient alone suffices,
and the argument sees more subgroups. We give the details to relate the
calculation to \cite[Question 1.2(b), Corollary 2.13 and Example 2.14]{LSZ}.
Recall that two varieties are $\LL$-equivalent if some power of $\LL$
annihilates the difference of their classes.

\begin{prop}\label{etale}
Let $A,B$ be finite sets for a finite Galois quotient $G$ of $\Gamma_{\Q}$.
If the associated finite \'etale schemes have equal classes in $\Red$,
then $|A^H|=|B^H|$ for every subgroup $H\le G$ with a normal $p$-subgroup
$P$ and cyclic quotient $H/P$ of order prime to $p$, for any prime $p$.
If $G$ itself has this form, the schemes are isomorphic.
\end{prop}
\begin{proof}
Fix such $H,P,p$ and an element $s\in H$ of order prime to $p$ generating
the quotient modulo $P$. One obtains such a lift by raising any lift
of a generator to the $p$-part of its order. In degree zero $\Phi_p$
gives $\F_p[A]$ and $\F_p[B]$. As above, inflation from $G$ is injective
on split groups. Restrict to $H$, take the Brauer quotient at $P$ and
evaluate the Brauer character at $s$. Explicitly, lift the eigenvalues
of $s$ to complex roots of unity by a fixed identification of the
groups of roots of order dividing $|s|$, and sum them with multiplicity.
These operations are additive. This is the usual fixed-point calculation
for permutation modules, cf.\ \cite[\S2]{BT}.

For a permutation module $\F_p[C]$ the quotient has basis $C^P$.
Indeed the other orbit sums are transfers, and transfers from proper
subgroups have zero coefficient at a fixed point. The action of $s$
permutes this basis. A cycle of length greater than one contributes all
roots of that order and hence zero to the sum. The result is $|C^H|$.
Since tensor products of permutation modules correspond to Cartesian
products, the test on the $n$th power of the virtual difference gives
$(|A^H|-|B^H|)^n$. Equality in $\Red$ forces one such power to vanish
after rationalization, so the marks agree. If $G$ itself has the given
form, every subgroup inherits it by intersecting with the normal
$p$-subgroup. The maximal-stabilizer argument in Section~\ref{sec:marks}
then identifies the sets.
\end{proof}

In particular let $\alpha,\beta\in\Q^\times$ have independent square
classes. The disjoint union of the three quadratic spectra for
$\alpha,\beta,\alpha\beta$ and the spectrum of
$\Q(\sqrt\alpha,\sqrt\beta)$ together with two rational points are the
pair in \cite[Example 2.14]{LSZ}. The whole Klein group fixes zero and
two points respectively. The schemes are therefore distinct in $\Red$
and are not $\LL$-equivalent. No condition on decomposition groups is
needed here. We next examine what these equalities force for arbitrary groups.

\section{A sharp degree bound for the mark test}\label{sec:threshold}

Call a finite group \emph{$p$-hypoelementary} if it has a normal
$p$-subgroup with cyclic quotient of order prime to $p$. Say
\emph{hypoelementary} if this holds for at least one prime. The prime
may depend on the subgroup being tested. This last family of groups is
closed under subgroups and quotients. For a finite group $G$ and a finite
$G$-set $A$, call the integer $|A^H|$ the \emph{mark} at $H$.

\begin{thm}\label{thm:24}
Let $A,B$ be finite sets for a finite group $G$. Suppose their marks
agree at every hypoelementary subgroup. If $|A|\le23$, then $A\simeq B$.
The bound $23$ is optimal for this implication.
\end{thm}

Testing only cyclic subgroups would already fail in degree six.
Webster \cite[Section 5]{Webster} gives a pair of degree $24$
indistinguishable in every characteristic. Our task is the lower
bound, allowing arbitrary numbers of orbits. Local integral equivalence
of subgroups, as in Sutherland \cite[Section 4.3]{Suth}, concerns
\emph{transitive} actions. We use no enumeration of transitive groups
of bounded degree. For permutation modules and tests at subgroups in
a fixed characteristic see also \cite{BT,Bartel,Webster}.

\begin{cor}[Theorem~\ref{D}]\label{cor:23}
Let $k$ be a field of characteristic zero and put
$\Red_k=(K_0(\Var_k)[\LL^{-1}]\otimes_{\mathbb Z}\Q)_{\rm red}$.
If finite \'etale schemes $Z,Z'$ over $k$ have equal images in
$\Red_k$ and $\deg Z\le23$, then they are isomorphic. In particular
this holds for $\LL$-equivalent schemes of these degrees.
\end{cor}
\begin{proof}
Take a common finite Galois splitting field. Proposition~\ref{etale}
applies over $k$ without change. Indeed Bittner's presentation is valid
over any such $k$, and the projective bundle, blowup and K\"unneth
maps used in Lemma~\ref{realization} are defined over $k$. To check
the decompositions by comparison, descend the finite diagram of
varieties and maps to a finitely generated subfield, embed that field
into $\C$, and use invariance of geometric \'etale cohomology under
algebraically closed extension. The resulting decompositions over
$\bar k$ are equivariant since their defining maps are. The argument
with inflation and the Brauer quotient is independent of $k$.
Thus the two geometric point sets have the marks in
Theorem~\ref{thm:24}. The mark at the trivial subgroup already
gives equality of degrees. Apply that theorem and finite \'etale descent.
\end{proof}

The sharpness example for the mark test need not have equal
motivic classes. The converse to the mark test in Proposition~\ref{etale}
for a general Galois quotient would be a separate assertion.

\subsection{The first subgroup that distinguishes the sets}

Suppose $A,B$ are not isomorphic. Choose a subgroup $H$ of minimal
order with unequal marks, using the maximal-stabilizer argument of
Section~\ref{sec:marks} for existence. Interchange $A,B$ if necessary
so that $e=|A^H|-|B^H|>0$. Then $H$ is not hypoelementary.
Take a quotient $K=H/N$ of smallest order that is not hypoelementary.
On the $N$-fixed points the marks for $K$ are the marks at the
corresponding inverse images in $H$. After canceling common orbits of
$A^N,B^N$ as $K$-sets we have sets $X,Y$ with
\begin{equation}\label{eq:min}
 |X|=|Y|\le |A|,\quad |X^K|=e,\quad |Y^K|=0,\quad
                  |X^J|=|Y^J|\quad(J<K).
\end{equation}
Here $K$ is nontrivial, and all its proper quotients are hypoelementary.
We have made no assumption that all its proper subgroups are
hypoelementary. Equality at them follows from the choice of $H$.

Write $\mu_K(J)=\mu(J,K)$ for the M\"obius function of the subgroup
lattice, with subgroups counted individually. Set
\[
                  t(K)=\frac12\sum_{J\le K}|\mu_K(J)|.
\]
For $K\ne1$ the sum of the signed values is zero, so $t(K)$ is
also the sum of the positive values.

\begin{lem}\label{mobcount}
Under \eqref{eq:min}, $|X|=|Y|=e\,t(K)$, and every prime for which
$K$ has a quotient of that prime order divides $e$.
\end{lem}
\begin{proof}
Let $x_J,y_J$ count points with stabilizer \emph{equal} to $J$,
as opposed to containing it. The mark at $J$ is the sum of these
counts over the overgroups of $J$. Inversion gives
\[
                           x_J-y_J=e\,\mu_K(J).
\]
They cannot both be positive, for the orbits of two such points
would be isomorphic. Taking absolute values and summing proves the
formula. For a maximal subgroup $M$, $\mu_K(M)=-1$, so $y_M=e$.
If $M$ is normal of prime index $p$, the points with stabilizer $M$
are partitioned into orbits of size $p$. This proves divisibility.
\end{proof}

\subsection{The solvable case}

We give the small M\"obius calculation explicitly, as it matters that
no cancellation occur in an absolute sum.

\begin{lem}\label{crapo}
Suppose $D$ is a nontrivial minimal normal abelian subgroup of $K$.
If $c$ is its number of complements in $K$, then
\[
                        t(K)=(1+c)t(K/D).
\]
Here the definition gives $t(1)=1/2$.
\end{lem}
\begin{proof}
For subgroups containing $D$ give $J$ weight $\mu_{K/D}(J/D)$.
For each complement $M$ and each $J\le M$, add weight
$-\mu_M(J)$. The sum of all weights on overgroups of any $I\le K$
is
\[
             {\bf 1}_{ID=K}-\#\{M:M\text{ is a complement and }I=M\}.
\]
Indeed the first summation is in the quotient lattice and a complement
contributes only when $I\le M$, in which case we sum in the lattice
of $M$. If $ID=K$ with $I<K$, then $I\cap D$ is normalized by
$I$ and by $D$ since $D$ is abelian. It must be trivial by minimality,
so $I$ is a complement. Thus the displayed sum is exactly
$\mathbf 1_{I=K}$ and the weights are $\mu_K$.
The two kinds of weights have disjoint supports. When several
complements contain $J$, they all identify the interval above $J$
in that complement with the interval above $JD/D$ in $K/D$.
Consequently all their contributions at $J$ have the same sign.
Summing absolute values gives the formula.
\end{proof}

\begin{lem}\label{smallt}
If $K$ is finite solvable and noncyclic, $t(K)\ge3$.
If in addition $K$ is not nilpotent, $t(K)\ge4$.
\end{lem}
\begin{proof}
Induct on the order. For any nontrivial group $C$ one has $t(C)\ge1$.
Take a minimal normal subgroup $D$, necessarily elementary abelian.
If it has no complement it lies in the Frattini subgroup $\Phi(K)$,
the intersection of all maximal subgroups. Indeed a maximal subgroup
missing $D$ would supplement it and hence complement it by the
argument above. In this case $K/D$ is noncyclic, since a generating set
modulo $\Phi(K)$ lifts to generators. If $K/D$ is nilpotent all maximal
subgroups of $K$ are normal, so $K$ is nilpotent. Induction now gives
both assertions by Lemma~\ref{crapo}.

Otherwise choose a complement $M$. It is nontrivial since $K$ is
noncyclic. If $D$ is noncentral, its subgroup of elements fixed by $M$
is normal in $K$ and therefore trivial. The normalizer of $M$ in $D$
is this same subgroup, as $D\cap M=1$. Thus the $D$-conjugates alone
give $|D|\ge3$ complements. This gives $t(K)\ge4$.
If $D$ is central it has prime order $p$ and $K=D\times M$.
For noncyclic $M$ apply induction and Lemma~\ref{crapo}.
For cyclic $M$, noncyclicity of $K$ implies $p\mid |M|$.
The graphs of the $p$ homomorphisms $M\to D$ give at least $p$
complements. This gives $t(K)\ge3$, and $K$ is then abelian.
\end{proof}

Return to the minimal quotient $K$ of \eqref{eq:min}. We first
check that a minimal normal subgroup $D$ of a solvable $K$ cannot
lie in $\Phi(K)$. Suppose it did and let $K/D$ be $p$-hypoelementary.
Write $U$ for the inverse image of its normal Sylow $p$-subgroup.
If $D$ is a $p$-group then $U$ is itself a normal Sylow $p$-subgroup
with cyclic quotient. Otherwise take $P$ a Sylow $p$-subgroup of $U$.
The Frattini argument gives $K=U N_K(P)=D N_K(P)$ since $U=DP$.
Hence $P$ is normal. The group $K/P$ is cyclic modulo the image of
$D$, which is contained in $\Phi(K/P)$. Thus $K/P$ is cyclic as
well. Either case contradicts our choice of $K$.

We may therefore write $K=D\rtimes M$ with $D$ elementary abelian.
Since a nontrivial solvable group has a prime order quotient,
$e\ge2$. The complement $M$ cannot be cyclic. Otherwise $D$ would
be a normal $p$-subgroup with cyclic quotient for $p$ the prime
dividing $|D|$, and the preimage of the $p$-part of that quotient
would be a normal Sylow $p$-subgroup with cyclic quotient.
If $D$ is noncentral we have seen that $c\ge3$. Thus
\[
                     e\,t(K)\ge 2\cdot4\cdot3=24 .
\]
If $D$ is central of prime order $p$ and $K$ has prime order quotients
for two different primes, then $e\ge6$, giving
$e\,t(K)\ge6\cdot2\cdot3$. In the remaining case $p$ is the sole
prime occurring as the order of a prime order quotient of $K$.
The nontrivial solvable group $M$ has a quotient of order $p$.
Its homomorphisms to $D$ give $c\ge p$. Moreover $M$ cannot be
nilpotent, since it would be a $p$-group and so would $K$.
Lemma~\ref{smallt} now yields $e\,t(K)\ge2\cdot3\cdot4=24$.

\subsection{The nonsolvable case}

Here we use two results on maximal subgroups. A nonsolvable finite
group has at least $21$ maximal subgroups \cite{Paz,Wu}. A finite
group with exactly two conjugacy classes of maximal subgroups is
solvable, by Adnan's result in the form of
\cite[Theorem 3.2]{Freedman}. The first bound counts individual
subgroups and the second counts classes.

Each maximal subgroup accounts for $e$ different points of $Y$ by
Lemma~\ref{mobcount}. If $e\ge2$ this gives $|Y|\ge42$.
Suppose $e=1$. Then $K$ has no prime order quotient, so it is
perfect. Its proper quotients are solvable and perfect, hence trivial.
Thus $K$ is nonabelian simple. There are at least three conjugacy
classes of maximal subgroups. Indeed the conjugates of one proper
subgroup $M$ cover at most $1+[K:M](|M|-1)<|K|$ elements,
whereas every element of this noncyclic group belongs to some maximal
subgroup. Two classes are excluded by the second result.

Every proper subgroup has index at least five, by the faithful coset
action and solvability of the symmetric group on four letters.
A nonmaximal proper subgroup has index at least twelve. The only
possible smaller index would arise from successive indices five and
two. An index-five subgroup gives a faithful action with image in
the alternating group $A_5$ by perfectness. This image has to be
$A_5$. Indeed a proper subgroup of $A_5$ has order at most twelve
by the same index bound applied to the simple group $A_5$, and
groups of order dividing $60$ and at most twelve are solvable.
For order twelve this follows by considering the action on the
Sylow $3$-subgroups, whose number is one or four. The stabilizer
$A_4$ has no index-two subgroup since it is generated by $3$-cycles.

Averaging the cyclic marks shows that $X$ and $Y$ have equal numbers
of orbits. Each maximal subgroup occurs as a stabilizer on $Y$,
so $X$ too has at least three orbits. Exactly one is a fixed point
and no maximal subgroup is a stabilizer on $X$. Thus
$|X|\ge 1+2\cdot12=25$. This finishes the lower bound of
Theorem~\ref{thm:24}.

\subsection{Rigidity at the first exceptional degree}

We identify the obstruction at equality. A section of a finite group
is a quotient of a subgroup.

\begin{prop}\label{prop:dihedral}
In degree $24$ any nonisomorphic pair passing the tests in
Theorem~\ref{thm:24} restricts on some subgroup to the inflation of
the following pair, in one order or the other. For
$K=\langle a,b\mid a^6=b^2=(ab)^2=1\rangle$ of order twelve and
$[J]=K/J$, it is
\begin{align*}
 X&=[\langle a^2\rangle]+[\langle b\rangle]+[\langle ab\rangle]
                      +[\langle a^3\rangle]+2[K],\\
 Y&=[\langle a^2,b\rangle]+[\langle a^2,ab\rangle]
                     +[\langle a\rangle]+[1]+2[\langle b,a^3\rangle].
\end{align*}
This pair of Webster \cite[(13)--(14)]{Webster} passes all the
tests and is nonisomorphic. In particular Corollary~\ref{cor:23}
extends through degree $24$ whenever the common splitting group
has no dihedral section of order twelve.
\end{prop}
\begin{proof}
First record two consequences of the proof of Lemma~\ref{smallt}.
A solvable noncyclic $M$ with $t(M)=3$ has a quotient $C_2^2$.
A solvable nonnilpotent $M$ with $t(M)=4$ has a quotient $S_3$.
Indeed we can factor out minimal normal subgroups in the Frattini
subgroup repeatedly, preserving the relevant property and the value
of $t$. At a complemented minimal normal subgroup the first case
requires a central subgroup of order $p$ and a cyclic complement
of order divisible by $p$. As $1+p\le3$, we have $p=2$ and the
claimed quotient. In the second case a central factor is impossible,
since the complement would itself be nonnilpotent. The noncentral
minimal normal subgroup has order three and its complement has
$t=1$, hence is cyclic. Factoring out the kernel in the complement
of its nontrivial action on $C_3$ gives $S_3$.

Now suppose equality holds in the degree bound. The group $K$ in
\eqref{eq:min} is solvable and $e=2$. In the noncentral case in the
proof we must have $|D|=3$ and $t(M)=3$. The nontrivial action
$M\to C_2$ on $D$ can be extended to a surjection $M\to C_2^2$
with this action as the first coordinate. Indeed the vector space
of homomorphisms to $C_2$ has dimension at least two, so we can
adjoin any independent homomorphism. This gives a quotient
$C_3\rtimes C_2^2\simeq S_3\times C_2$ of $K$. In the central
case equality forces $p=2$ and $t(M)=4$ with $M$ nonnilpotent,
giving the very same quotient. The quotient is dihedral of order
twelve. Its Sylow $2$-subgroups are not normal and its quotient by
the normal Sylow $3$-subgroup is not cyclic. It is therefore not
hypoelementary, and minimality of $K$ forces the quotient map to
be an isomorphism.

For clarity we check the displayed actions. There are three index-two
maximal subgroups and three Klein four maximal subgroups. They exhaust
the maximal subgroups by the dihedral presentation. The central
involution subgroup lies in four of them, the subgroup of order
three in three, and each of the six reflection subgroups in two.
These are all the nontrivial nonmaximal proper subgroups. The values
of $\mu_K$ there are respectively $3,2,1$, and $\mu_K(1)=-6$.
In $[J]$ the number of points with stabilizer exactly $J$ is
$[N_K(J):J]$, and conjugate stabilizers have equal counts.
The three Klein four subgroups are conjugate and self-normalizing.
Each reflection subgroup has normalizer of order four, and the two
reflection classes are represented by $b$ and $ab$. Thus the differences
of exact stabilizer counts in the display are $2\mu_K$ everywhere.
Both cardinalities are $24$. All proper marks agree, and the mark
at $K$ differs by two, proving sharpness.

Finally these exact stabilizer counts determine the pair uniquely
after cancellation, by Lemma~\ref{mobcount}. At equality no points
were lost in taking $N$-fixed points or in canceling common orbits.
This proves the assertion about restriction and inflation.
\end{proof}

One cannot infer an equality in the Grothendieck ring from this last
calculation. It identifies the first possible ambiguity of a particular
collection of additive tests. It also explains why a larger test
family than ordinary character theory is effective even in small degree.

\section{How much does a companion count record?}\label{sec:changes}

In this final section we return to the families over $\Q$. The
companion count can lose information on passing to the Grothendieck
ring. We give the optimal extent of that loss in the situation of
Theorem~\ref{thm:total}. We then determine the complexity of a
threshold test on an arbitrary fixed list of powers.

\subsection{The minimum number of visible classes}

For a product $Z$ as in the counting formula in Section~\ref{sec:marks}
write $r(Z)$ for the number of distinct images in $\Red$ of its
companions. For a positive integer $c$, define
\[
              \lambda(c)=1+\sum_{p\ {\rm prime}}v_p(c)(p-1),
\]
where $v_p$ is the usual exponent in the prime factorization.

\begin{thm}\label{thm:min}
Among products whose indexing action factors through a finite
$p$-group for some prime $p$, and with exactly $c$ companion classes,
the minimum of $r$ is $\lambda(c)$. It is attained using the same
Klein four extension for every $c$. In particular
\[
                        c(Z)\le 2^{r(Z)-1},
\]
with equality possible for every positive value of $r$.
\end{thm}
\begin{proof}
First combine equivalent types, and let $n_i=|\mathcal L(A_i)|$ in
the resulting list. Orbit multiplicities put $B^+(G)$ in a finite
power of $\N$ with a translation-invariant lexicographic order. If
$U,V$ are nonempty finite sets in this monoid, the sumset has size
at least $|U|+|V|-1$. List the sums of the elements of $U$ in
increasing order with the first element of $V$, then the sums of the
last element of $U$ with the remaining elements of $V$. The list
strictly increases throughout. Iterating, the counting formula gives
\[
               r(Z)\ge 1+\sum_i(n_i-1),\qquad c(Z)=\prod_i n_i.
\]
Replacing a factor $ab$ by $a,b$ decreases the sum on the right
by $(a-1)(b-1)$. Splitting into primes gives the required lower
bound, and $n_i\le 2^{n_i-1}$ gives the exponential inequality.

Conversely list the prime factors of $c$ with repetition as $q_i$.
For each one choose a different type $u_i$ and take
$A_i=(q_i-1)S$. The choices in Lemma~\ref{list} are
$A_i+j_i(D-S)$ in the group of virtual sets, with
$0\le j_i\le q_i-1$. Their totals are distinguished precisely by
$\sum j_i$, which takes every integral value between its two
extremes. This proves equality. For $c=1$ use a single copy of
$X_1$. Taking all $q_i=2$ gives the final assertion.
\end{proof}

For example $c=12$ forces at least five images, and multiplicities
$1,1,2$ of $S$ on three different types attain five. For prime $c$
every companion must already have a different image.

\subsection{One count can determine all comparisons}

Fix nonempty finite $G$-sets $A_1,\ldots,A_d$ for a finite Galois
quotient $G$ of $\Gamma_{\Q}$. Allow the parameters to vary independently
and put
\[
            Z(\mathbf u)=\prod_{i=1}^d X_{u_i}^{A_i},
               \qquad \mathbf u\in\PP^1(\Q)^d .
\]
This is the fibre of a smooth projective family. For an orbit take
restriction of scalars after base change of the family to the field
of its stabilizer, along the associated finite \'etale cover of the
base. After a finite splitting extension this gives the required
permuted product. Projectivity also follows by descending the external
product of the copies of one relative ample line bundle, which has
the permutation linearization. Lemma~\ref{pieces} gives a single
piecewise isomorphism class of inputs.

Write $\pi(\mathbf u)$ for the partition of $\{1,\ldots,d\}$ by
$u_i\sim u_j$. For any partition $\pi$ set
\begin{equation}\label{eq:table}
             C(\pi)=\prod_{I\in\pi}
                        \left|\mathcal L\left(\sum_{i\in I} A_i\right)\right|.
\end{equation}
Then $c(Z(\mathbf u))=C(\pi(\mathbf u))$. Every partition is
realized by (G1). On merging two blocks, the new local choices contain
all sums of the two old choices. In particular for $p$-group actions
the set of possible total classes can only grow on coarsening.
The count of actual forms can go either way, as the proofs of
Theorems~\ref{A} and~\ref{C} show.

\begin{prop}\label{prop:encode}
For each $d$ one can choose positive integers $b_1,\ldots,b_d$ so
that for $A_i=b_i S$ the single integer $c(Z(\mathbf u))$ determines
the entire partition $\pi(\mathbf u)$. Nevertheless the set of images
of companions in $\Red$ is independent of $\mathbf u$.
\end{prop}
\begin{proof}
In indeterminates $z_i$ consider the polynomial for each partition
\[
                   P_\pi=\prod_{I\in\pi}\left(1+\sum_{i\in I} z_i\right).
\]
These polynomials are distinct by unique factorization, because the
linear factors have constant term one and the variables present in a
factor give its block. The product of all pairwise differences is
therefore a nonzero polynomial over $\Q$. It cannot vanish at every
positive integral tuple, by induction on the number of variables and
the univariate root bound. Choose a tuple $\mathbf b$ at which it is
nonzero. Lemma~\ref{list} gives $C(\pi)=P_\pi(\mathbf b)$, proving
the first assertion by finite lookup. If $b=\sum b_i$, all totals
are exactly $(b-j)S+jD$ for $0\le j\le b$, irrespective of the
partition. Theorem~\ref{thm:total} proves the second assertion.
\end{proof}

Thus for any fixed number of c.e. predicates one such count can give
all their truth values on an input. Use one pair of labels per
predicate and identify a pair when its predicate is enumerated, never
identifying labels in different pairs. Applying (G1) to these
equivalences simultaneously on all inputs realizes the specified
comparisons. We give the general argument next.

\subsection{Exact complexity of a test}

For $b\in\{0,1\}$, say that a predicate admits $n$ changes from $b$
if its indicator is the pointwise limit of a total computable binary
function $f(x,s)$ with $f(x,0)=b$ and at most $n$ indices $s$ with
$f(x,s+1)\ne f(x,s)$ for each $x$. For $b=0$ and $n\ge1$ these
are the $n$-c.e.\ sets of the finite Ershov hierarchy
\cite[Definition 3]{Ershov}. The bound zero gives the constant predicate.

Choose a binary test $F$ on the finite set of entries of
\eqref{eq:table}. Let $\pi_0$ be the discrete partition. Set
$b=F(C(\pi_0))$ and let $n$ be the largest number of changes of
$F(C(\pi))$ along a chain of strictly coarser partitions starting
at $\pi_0$. We allow chains that skip intermediate partitions.

\begin{thm}\label{thm:changes}
The predicates
\[
                      x\longmapsto F(c(Z(\mathbf u(x))))
\]
as $\mathbf u$ ranges over total computable parameter sequences are
exactly the predicates admitting $n$ changes from $b$.
\end{thm}
\begin{proof}
For an input $x$, begin at $\pi_0$. As witnesses to $u_i(x)\sim u_j(x)$
are enumerated, merge the corresponding blocks, taking equivalence
closure after each stage. This procedure can be scheduled with stage
zero empty, including the time to compute the parameters. The limit
partition is correct since every true comparison is eventually
enumerated. Evaluating the finite table on this chain proves the
upper bound. Only fixed finite data enter the table, so this requires
no uniform computation of an isomorphism of varieties.

Conversely take a chain attaining the maximum. Retain its initial
partition and the partition at each change, obtaining
$\rho_0,\ldots,\rho_n$ with alternating outputs. Suppose $f(x,s)$
is an approximation as in the definition. On symbols $(x,i)$ impose
the identifications of $\rho_j$ when the approximation on $x$
makes its $j$th change. Include the discrete partition at stage zero
and keep different $x$ separate. The union is a c.e.\ equivalence
relation because the imposed partitions are nested. After computably
coding the symbols by natural numbers, (G1) supplies a single
computable map to rational parameters preserving and reflecting this
relation. On input $x$ take its $d$ outputs. The final partition is
exactly $\rho_j$ for the actual number $j$ of changes, and its test
value is the limit of the approximation.
\end{proof}

\subsection{Every finite level by a single inequality}

A general binary test is unnecessary to attain arbitrarily high
levels. Even a strict comparison with the value at the discrete
partition suffices.

\begin{cor}\label{cor:hierarchy}
For every $n\ge1$ there is a smooth projective family of the above
form on $(\PP^1_{\Q})^{n+1}$ and an integer $T$ such that the
parameter set $c(Z(\mathbf u))>T$ is $n$-c.e.\ complete under
many-one reductions. All rational inputs are piecewise isomorphic.
\end{cor}
\begin{proof}
Use $V$ and the notation of Lemma~\ref{list}. A block with indexing
set $2a\one+bB$ contributes $1+\min(a,b)$ choices. Put
$h=\lfloor n/2\rfloor$ and $T=2\cdot 2^h$. Start with a distinguished
label $2\one+bB$, with $b=2^{n+2}$, and labels numbered $1$ through
$n$. Every even label carries $S$. The odd label $2j+1$ carries
$2(2^{j+1}-1)\one$ for $j\ge0$. Thus the discrete count is $T$.

Merge the labels in numerical order into the distinguished block.
After $2j$ mergers that block contributes $k=2^{j+1}$ and there
remain $h-j$ free even labels contributing two choices each.
The next odd merger increases the distinguished contribution to
$2k-1$ without changing any of those factors of two. The following
even merger increases it to $2k$ while removing one factor of two.
These statements follow inductively from the block formula, since
$a$ in the distinguished block always stays below the initial $b$.
The total count therefore equals $T$ at even steps and exceeds $T$
at odd steps, including a possible final unpaired odd step.
This gives $n$ changes, the maximum possible with $n+1$ labels.
Apply Theorem~\ref{thm:changes} and use a computable enumeration
with computable inverse for the rational tuples.
\end{proof}

For $n=3$ the distinguished block contributes successively $2,3,4,7$,
while the full counts are $4,6,4,7$. The temporary factor of two
is carried by the separate even label. This is why the count can
fall even as the list of known isomorphisms grows.

\end{document}